\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[auth-lg]{authblk}
\usepackage[margin=29mm,top=26mm]{geometry}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={A linear upper bound for Berge saturation of finite graph families},
  pdfauthor={Xuanyu Cao, Qiankun Liu, and Chunxiang Wang},
  pdfsubject={Berge saturation of finite graph families},
  pdfkeywords={Berge hypergraph, saturation number, feedback vertex set, girth}
}
\newtheorem{theorem}{Theorem}
\newtheorem{claim}{Claim}
\newtheorem{conjecture}{Conjecture}

\newenvironment{claimproof}
  {%
   \begin{proof}[Proof of Claim~\theclaim]}
  {\end{proof}}

\newcommand{\FF}{\mathcal{F}}
\newcommand{\HH}{\mathcal{H}}
\newcommand{\AAc}{\mathcal{A}}
\newcommand{\BB}{\mathcal{B}}
\newcommand{\DD}{\mathcal{D}}
\newcommand{\PP}{\mathcal{P}}
\newcommand{\Berge}{\mathrm{Berge}\text{-}}
\DeclareMathOperator{\sat}{sat}
\newcommand{\doititle}[2]{\href{https://doi.org/#1}{\emph{#2}}}
\newcommand{\arxivlink}[1]{\href{https://arxiv.org/abs/#1}{\texttt{arXiv:#1}}}

\title{\bfseries A linear upper bound for Berge saturation\\
  of finite graph families}
\author[1]{Xuanyu Cao}
\author[2]{Qiankun Liu}
\author[1,3,*]{Chunxiang Wang}

\affil[1]{School of Mathematics and Statistics, Central China Normal University,
  \mbox{152 Luoyu Road, Wuhan 430079, China}}
\affil[2]{Department of Mathematics, University of Mississippi,
  Oxford, MS 38677, USA}
\affil[3]{Hubei Key Laboratory of Mathematical Sciences,
  \mbox{Central China Normal University, Wuhan 430079, China}}
\affil[ ]{\href{mailto:2025112111@mails.ccnu.edu.cn}{\texttt{2025112111@mails.ccnu.edu.cn}}
  (X.~Cao), \href{mailto:qliu5@go.olemiss.edu}{\texttt{qliu5@go.olemiss.edu}} (Q.~Liu)}
\affil[*]{Corresponding author. \href{mailto:wcxiang@mail.ccnu.edu.cn}{\texttt{wcxiang@mail.ccnu.edu.cn}}
  (Chunxiang Wang)}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Let $\FF$ be a nonempty finite family of simple graphs, each with at
least one edge. A $k$-uniform hypergraph is Berge-$\FF$-saturated if it
contains no Berge copy of any member of $\FF$, but adding any missing
$k$-edge creates such a copy. Let $\sat_k(n,\Berge\FF)$ be the minimum
number of edges in such a hypergraph on $n$ vertices. We prove that,
for every fixed $k\ge2$, this number is either eventually constant or
lies between $\lfloor n/k\rfloor$ and $Cn$ for all sufficiently large
$n$, where $C$ depends only on $\FF$ and $k$. The lower bound is sharp.
In particular, this proves the linear upper bound conjectured by
English, Gordon, Graber, Methuku and Sullivan. For the upper bound,
we construct a Berge-$\FF$-free hypergraph and select a graph $F\in\FF$
such that adding more than $Dn$ edges forces a Berge copy of $F$,
where $D$ depends only on $\FF$ and $k$.
\end{abstract}



\section{Introduction}

All graphs and hypergraphs are finite and simple. For a graph or hypergraph
$H$, we write $V(H)$ and $E(H)$ for its vertex and edge sets,
$e(H)=|E(H)|$, and $d_H(v)$ for the number of edges containing $v$.
For a graph $G$, let $N_G(v)$ denote the neighborhood of $v$.
For $X\subseteq V(G)$, write $G[X]$ for the subgraph induced by $X$
and $G-X$ for the subgraph induced by $V(G)\setminus X$. We call $X$
a \emph{vertex cover} if $G-X$ is edgeless and a \emph{feedback vertex
set} if $G-X$ is a forest. A hypergraph is \emph{$k$-uniform} if every
edge has size $k$.

A \emph{Berge copy} of a graph $G$ in a hypergraph $\HH$, or a
\emph{Berge-$G$}, consists of two injections
$\phi\colon V(G)\to V(\HH)$ and $\psi\colon E(G)\to E(\HH)$
such that $\{\phi(u),\phi(v)\}\subseteq\psi(uv)$ for every $uv\in E(G)$.
We call the vertices in $\phi(V(G))$ the \emph{core vertices} and
$\psi(uv)$ the \emph{representative} of $uv$. Different representatives
may intersect and may contain other core vertices. Since the edges
incident with $v$ have distinct representatives through $\phi(v)$,
we have $d_{\HH}(\phi(v))\ge d_G(v)$ for every $v\in V(G)$. The
injection $\phi$ also assigns distinct images to the isolated vertices
of $G$. A Berge cycle of length $\ell$ is a Berge copy of the cycle
$C_\ell$.

Let $k\ge2$ and let $\FF$ be a nonempty finite family of graphs, each
with at least one edge. A $k$-uniform hypergraph $\HH$ is
\emph{Berge-$\FF$-free} if it contains no Berge-$G$ with $G\in\FF$.
For a missing $k$-set $e$, write $\HH+e$ for the hypergraph obtained
by adding $e$ to $\HH$. We call $\HH$ \emph{Berge-$\FF$-saturated}
if it is Berge-$\FF$-free and, for every missing $k$-set $e$, the
hypergraph $\HH+e$ contains a Berge-$G$ for some $G\in\FF$. The
\emph{saturation number} $\sat_k(n,\Berge\FF)$ is the minimum number
of edges in such a saturated hypergraph on $n$ vertices.
For $\FF=\{F\}$ we write $\sat_k(n,\Berge F)$.

The restrictions on $\FF$ exclude two degenerate cases. For the
empty family only the complete $k$-uniform hypergraph is saturated.
If $\FF$ contains an edgeless graph, then for all sufficiently large
$n$ no $n$-vertex hypergraph is Berge-$\FF$-free.

When $k=2$, this is the usual graph saturation problem. Erd\H{o}s,
Hajnal and Moon~\cite{EHM} initiated its study by determining the
saturation number of a complete graph. K\'aszonyi and Tuza~\cite{KT}
proved a linear upper bound for every fixed finite family of graphs.
For a fixed finite family of $k$-uniform hypergraphs, Pikhurko~\cite{P}
proved the general upper bound $O(n^{k-1})$. This bound applies to
Berge saturation as well. Indeed, a Berge copy of $G$ uses at most
$|V(G)|+(k-2)e(G)$ vertices in its core and representatives together,
so only finitely many forbidden hypergraphs arise up to isomorphism.

Gerbner and Palmer~\cite{GP} extended the notion of Berge paths and
cycles to arbitrary graphs. English, Gordon, Graber, Methuku and
Sullivan~\cite{EGGMS} introduced the corresponding saturation problem.
Two of their results illustrate how the forbidden graph can affect the
growth rate. For fixed $k\ge3$ and $t\ge1$, they showed that
$\sat_k(n,\Berge tK_2)=t-1$ for $n\ge k(t-1)$, where $tK_2$ is a
matching of size $t$. For the triangle they obtained
$\sat_k(n,\Berge K_3)=\lceil(n-1)/(k-1)\rceil$ for $n\ge k+1$.

Several authors proved linear upper bounds for broader classes of
graphs. English, Gerbner, Methuku and Tait~\cite{EGMT} established
the bound for every graph $F$ when $3\le k\le5$. For arbitrary $k$,
Gerbner, Patk\'os, Tuza and Vizer~\cite{GPTV} proved it for complete
$r$-partite graphs with $r\ge3$ nonempty parts. They also proved it
for graphs with degree sequence $d_1\le d_2\le\cdots\le d_m$ in which
two adjacent vertices have degrees $d_1$ and $d_2$.
English, Kritschgau, Nahvi and Sprangel~\cite{EKNS} gave two further
sufficient conditions. The first requires a vertex cover of size less
than twice the minimum degree. The second requires a feedback vertex
set of size less than the girth.
Xie~\cite[Theorem~1.2]{Xie} recently proved
$\sat_k(n,\Berge F)=O_{F,k}(n)$ for every fixed $k\ge2$ and every
fixed graph $F$ with an edge.

The single-graph result leaves a difficulty for families. A hypergraph
saturated with respect to one member may already contain a Berge copy
of another. Even for $k=2$, the star $K_{1,n-1}$ is a minimum
$K_3$-saturated graph and contains $K_{1,3}$ whenever $n\ge4$.

The following conjecture appears as Conjecture~6.3 in the 2017
preprint of~\cite{EGGMS} and as Conjecture~8 in the second edition of
the survey by Currie, Faudree, Faudree and Schmitt~\cite{CFFS}.
We state it with the nondegeneracy assumptions made above.

\begin{conjecture}[English, Gordon, Graber, Methuku and Sullivan]\label{conj:linear}
For every fixed integer $k\ge2$ and every fixed nonempty finite family
$\FF$ of simple graphs, each with at least one edge, we have
$\sat_k(n,\Berge\FF)=O_{\FF,k}(n)$.
\end{conjecture}

We prove Conjecture~\ref{conj:linear} and show that even for families
the saturation number is either eventually constant or of linear order.
The lower bound in the linear case is sharp.

\begin{theorem}\label{thm:main}
Let $k\ge2$ be an integer and let $\FF$ be a nonempty finite family
of simple graphs, each with at least one edge. Exactly one of the
following alternatives holds.
\[
\begin{aligned}
\textup{(i)}\quad  &\sat_k(n,\Berge\FF)=c
                    &&\text{for every } n\ge n_0,\\[2pt]
\textup{(ii)}\quad &\lfloor n/k\rfloor\le\sat_k(n,\Berge\FF)\le Cn
                    &&\text{for every } n\ge n_0.
\end{aligned}
\]
The constants $n_0\in\mathbb Z_{>0}$, $c\in\mathbb Z_{\ge0}$ and $C>0$
depend only on $\FF$ and $k$. If no member
of $\FF$ has a component isomorphic to $K_2$, then \textup{(ii)} holds.
Equality in the lower bound is attained for $\FF=\{P_3\}$, where $P_3$
is the path on three vertices.
\end{theorem}

\section{The proof of Theorem~\ref{thm:main}}

\begin{proof}
Fix $\FF$ and $k$, and write $f(n)=\sat_k(n,\Berge\FF)$ and
$M=\max_{G\in\FF}|V(G)|$. We first show that if $n\ge M$ and
$f(n)<\lfloor n/k\rfloor$, then $f(m)=f(n)$ for every $m\ge n$.
The key observation is that in this case the edges of a minimum
saturated hypergraph cover at most $kf(n)\le n-k$ vertices, leaving
at least $k$ vertices isolated.

To compare consecutive values of $f$, let $\HH$ be a $k$-uniform
hypergraph on $n\ge M$ vertices and let $\HH'$ be obtained by adjoining
an isolated vertex $u$. The two hypergraphs contain Berge copies of
exactly the same members of $\FF$. Indeed, if a Berge-$G$ in $\HH'$
uses $u$, then $u$ is the image of an isolated vertex of $G$. At most
$|V(G)|-1$ old vertices belong to the core. Since $n\ge |V(G)|$, we may
move the image of this isolated vertex to an old vertex outside the
core, keeping all representatives unchanged.

It follows that if $\HH'$ is Berge-$\FF$-saturated, then so is $\HH$.
For any missing $k$-set $e$ on the old vertices, apply the preceding
observation to $\HH+e$ and $\HH'+e$. A forbidden copy in $\HH'+e$
yields one in $\HH+e$.

Conversely, suppose that $\HH$ is saturated and has at least $k$
isolated vertices. Then $\HH'$ is also saturated. It suffices to check
a missing $k$-set $e$ containing $u$. Since $e$ contains only $k-1$
old vertices, some isolated vertex $v$ of $\HH$ lies outside $e$.
Interchanging $u$ and $v$ fixes all edges of $\HH'$ and sends $e$ to
a missing $k$-set $e'$ of $\HH$. The same interchange carries a
forbidden copy in $\HH+e'$ to one in $\HH'+e$.

Now suppose that $n\ge M$ and $f(n)<\lfloor n/k\rfloor$. As observed
above, a minimum saturated hypergraph on $n$ vertices has at least $k$
isolated vertices. Adjoining one more gives $f(n+1)\le f(n)$.
Conversely, a minimum saturated hypergraph on $n+1$ vertices has an
isolated vertex since $kf(n+1)\le n-k$. Deleting it gives
$f(n)\le f(n+1)$. Thus $f(n+1)=f(n)$. Since the threshold
$\lfloor n/k\rfloor$ is nondecreasing, induction gives
\[
 n\ge M \quad\text{and}\quad f(n)<\lfloor n/k\rfloor
 \quad\Longrightarrow\quad f(m)=f(n)\quad\text{for all }m\ge n.
\]
Hence if \textup{(i)} fails, then $f(n)\ge\lfloor n/k\rfloor$ for
every $n\ge M$.

If no member of $\FF$ has a $K_2$ component, a saturated hypergraph
cannot have $k$ isolated vertices. Indeed, adding an edge on those
vertices would create a forbidden copy in which the new edge must be
a representative. Both endpoints of the graph edge it represents
would have degree one, giving a $K_2$ component. Thus
$kf(n)\ge n-k+1$, which implies $f(n)\ge\lfloor n/k\rfloor$.

The example $\FF=\{P_3\}$ shows that the lower bound is sharp.
Two distinct $k$-edges form a Berge-$P_3$ exactly when they intersect.
For intersecting edges, choose a common vertex as the middle vertex
and one vertex from each set difference as the ends. Thus the
saturated hypergraphs are precisely the maximal matchings. Each leaves
fewer than $k$ vertices uncovered and has exactly $\lfloor n/k\rfloor$
edges.

To prove the upper bound, it suffices to construct a Berge-$\FF$-free
hypergraph $\HH_0$ on $n$ vertices such that every Berge-$\FF$-free
\emph{extension} of $\HH_0$ has $O_{\FF,k}(n)$ edges. Here an extension
is obtained by adding $k$-edges on the same vertex set. Indeed, any
inclusion-maximal Berge-$\FF$-free extension is saturated.

Our construction builds on~\cite{EGMT,EKNS}
and~\cite[Construction~3.1]{Xie}. We select a single graph $F\in\FF$
and arrange that adding sufficiently many edges to $\HH_0$ forces a
Berge-$F$. The difficulty is to keep $\HH_0$ free of Berge copies of
\emph{every} member of $\FF$. When every member contains a cycle, we
use two successive minimizations to select $F$ and a feedback vertex
set $S$ of $F$. The second minimum controls both the number of
representatives needed to complete $F$ and the degrees that would be
required by a forbidden copy in $\HH_0$.

The added edges will supply a Berge copy of a forest. To control
where its core vertices lie, we adapt the proof of Lemma~2.2 in the
preprint version of~\cite{EGMT}, allowing a bounded exceptional set
and several tree components. We take $\binom{t}{k}=0$ for $0\le t<k$.

\begin{claim}\label{cl:forest}
Let $P$ be a forest on $p\ge1$ vertices and let $\DD$ be a $k$-uniform
hypergraph on $n$ vertices. Given integers $z\ge0$ and $b\ge1$, suppose
that $V(\DD)$ is the disjoint union of $Z,B_1,\ldots,B_m$, with
$|Z|\le z$ and $|B_i|\le b$ for all $i$. Put $D=\binom{z+bp}{k}+p$.
If $e(\DD)>Dn$, then $\DD$ contains a Berge-$P$ whose core vertices
avoid $Z$ and lie in pairwise distinct sets $B_i$.
\end{claim}

\begin{claimproof}
Repeatedly delete a vertex of current degree at most $D$ together with
all its incident edges. Since at most $Dn$ edges are deleted, a nonempty
hypergraph $\DD'$ of minimum degree greater than $D$ remains. It has
more than $z+bp$ vertices, since otherwise it would have at most
$\binom{z+bp}{k}$ edges in total.

Root each component of $P$. Embed the components one at a time in $\DD'$,
placing each parent before its children. At each step let $W$ be the
union of $Z$ and all sets $B_i$ already containing a core vertex.
Since $|W|\le z+bp<|V(\DD')|$, we can place any new root in
$V(\DD')\setminus W$. This also handles isolated vertices of $P$.

Suppose that a parent has been mapped to $u$. At most $\binom{z+bp}{k}$
edges of $\DD'$ lie entirely in $W$, and fewer than $p$ edges have been
used as representatives. The degree of $u$ in $\DD'$ therefore
guarantees an unused edge through $u$ that meets $V(\DD')\setminus W$.
Use this edge as the representative of the next parent--child edge and
place the child at a vertex of that edge outside $W$. Thus the child
lies in a previously unused set $B_i$.
\end{claimproof}

Let $s$ be the minimum size of a feedback vertex set over all members
of $\FF$. If $s=0$, choose a forest $P\in\FF$. Apply Claim~\ref{cl:forest}
with $Z=\varnothing$, $z=0$, $b=1$ and singleton sets $B_i$. Every
hypergraph with more than $Dn$ edges then contains a Berge-$P$.
Thus the empty hypergraph serves as $\HH_0$, proving the upper bound
in this case.

We may therefore assume that $s\ge1$. Let $\PP$ consist of all pairs
$(G,X)$ such that $G\in\FF$, $X$ is a feedback vertex set of $G$ and
$|X|=s$. To choose a pair from $\PP$, we examine how the components
of $G-X$ attach to $X$. For each $(G,X)\in\PP$, let $R(G,X)$ be the
union of the vertex sets of
those components of $G-X$ that contain an edge $uv$ with $d_G(u)\ge2$
and $d_G(v)\ge2$. Both degrees are taken in the original graph $G$.
By taking whole components we ensure that every edge leaving $R(G,X)$
ends in $X$.

\begin{claim}\label{cl:choice}
For every $(G,X)\in\PP$, the set $R(G,X)$ is nonempty. Define
\[
  \rho(G,X)=\max_{v\in R(G,X)} |N_G(v)\cap X|
  \qquad\text{and}\qquad
  q=\min_{(G,X)\in\PP}\rho(G,X).
\]
Then $1\le q\le s$. For each $(G,X)\in\PP$, some vertex in $R(G,X)$
has at least $q$ neighbors in $X$ and a neighbor in $R(G,X)$.
\end{claim}

\begin{claimproof}
Fix $(G,X)\in\PP$ and $x\in X$. By minimality of $s$,
$X\setminus\{x\}$ fails to meet some cycle of $G$. This cycle passes
through $x$ because $G-X$ is a forest. Deleting $x$ leaves a path
with at least one edge. All vertices of the path have degree at least
two in $G$, and both ends are adjacent to $x$. Hence the path lies in
$R(G,X)$, and $1\le\rho(G,X)\le s$. This gives $1\le q\le s$.
A vertex attaining the maximum in $\rho(G,X)$ has at least $q$ neighbors
in $X$. Its component in $G-X$ contains an edge, so it also has a
neighbor in that component.
\end{claimproof}

Choose $(F,S)\in\PP$ with $\rho(F,S)=q$. Put $R=R(F,S)$, $T=F[R]$
and $J=F-R$. Then $T$ is a forest. The edges of $F$ consist of the
edges of $J$, the edges of $T$ and the edges between $R$ and $S$.
By our choice of $(F,S)$, every $v\in R$ satisfies
$|N_F(v)\cap S|\le q$. Also, every edge of $J-S$ has an endpoint of
degree one in $F$, since its component in $F-S$ did not contribute to $R$.

For example, take $\FF=\{K_4,2K_3\}$. Both graphs have minimum
feedback vertex set size two. For $K_4$, deleting any two vertices
leaves an edge whose ends each have two neighbors in the deleted set,
so $\rho(K_4,X)=2$. For $2K_3$, deleting one vertex from each triangle
leaves two edges whose ends each have just one such neighbor, so
$\rho(2K_3,X)=1$. Thus $s=2$, $q=1$ and $F=2K_3$. We will see below
why choosing $K_4$ instead would cause a problem.

To extend a Berge copy of $T$ to one of $F$, we must represent the
edges between $R$ and $S$. Each $v\in R$ has at most $q$ neighbors
in $S$. For each such $v$, we shall obtain the required representatives
from a separate copy of a fixed $k$-uniform hypergraph on $S\cup B$,
where $B$ is a bounded set of new vertices. These copies will share
$S$ and be disjoint outside it.

When $2\le q\le s<k$, the construction requires a bipartite graph of
large girth. We give a proof of the following special case of the
existence of graph lifts of arbitrarily large girth~\cite{EJ}.
Recall that $M=\max_{G\in\FF}|V(G)|$. We regard the girth of a
forest as infinite.

\begin{claim}\label{cl:lift}
Suppose $q\ge2$. For every integer $a\ge2$ there is a finite bipartite
graph $L$ of girth greater than $2M$ with nonempty parts $B$ and $Y$,
and a partition $Y_1,\ldots,Y_q$ of $Y$, such that each $b\in B$
has exactly one neighbor in each $Y_i$ and each $y\in Y$ has degree $a$.
\end{claim}

\begin{claimproof}
Start with $K_{a,q}$, taking the $q$ vertices on the right as singleton
classes. Given the current graph $D$, replace each vertex $u$ by the
vertices $(u,\xi)$ with $\xi\in\mathbb F_2^{E(D)}$. For each edge
$e=uv$ with $u$ on the left and each $\xi$, join $(u,\xi)$ to
$(v,\xi+\mathbf e_e)$, where $\mathbf e_e$ is the unit vector
indexed by $e$. Each new vertex inherits the side and, on the right,
the class of its projection.
Projection maps every neighborhood bijectively onto the neighborhood
of its image. In particular, the degrees and the condition on the
classes are preserved.

Suppose $D$ has finite girth $h$. A cycle of length at most $h$ in the
new graph would project to a closed walk of the same length in $D$
with no immediate reversal, even at the junction of its last and first
edges. Indeed, distinct neighbors of a lifted vertex have distinct
projections. A shortest nonempty closed segment of the walk is
therefore a simple cycle and has length at least $h$. Hence the whole
walk is a simple cycle of length $h$. Traversing it changes each of
$h$ distinct coordinates
exactly once, making a return to the initial vector impossible.
Thus each step strictly increases the girth whenever it is finite,
and finitely many steps suffice.
\end{claimproof}

We can now construct the required hypergraph. Property~\textup{(i)}
below supplies the representatives for the edges between $R$ and $S$.
We will use \textup{(ii)} and \textup{(iii)} to rule out forbidden
Berge copies in $\HH_0$.

\begin{claim}\label{cl:block}
There are a finite nonempty set $B$ disjoint from $S$ and a $k$-uniform
hypergraph $\BB$ on $S\cup B$ in which every edge meets $B$ and the
following properties hold.
\begin{enumerate}
\setlength{\itemsep}{0pt}
\item[\textup{(i)}] For each $b\in B$ and each $Q\subseteq S$ with
$|Q|\le q$, the pairs $\{b,x\}$, $x\in Q$, have distinct
representatives in $\BB$.
\item[\textup{(ii)}] For $3\le\ell\le M$, no Berge cycle of length
$\ell$ in $\BB$ has all its core vertices in $B$.
\item[\textup{(iii)}] Either every edge meets $B$ in exactly one vertex
or every vertex of $B$ has degree at most $q$ in $\BB$.
\end{enumerate}
\end{claim}

\begin{claimproof}
If $s\ge k$, take $B=\{b\}$ and order $S$ cyclically. For each
$x\in S$, let $I_x$ be the interval of $k-1$ consecutive vertices
starting at $x$. Use the edge $\{b\}\cup I_x$ to represent $\{b,x\}$.
Each interval has a unique first vertex whose predecessor is outside
the interval, since $1\le k-1<s$. Thus the edges are distinct.
Properties (ii) and (iii) follow from $|B|=1$.

If $s<k$ and $q=1$, take $|B|=k-s$ and let $S\cup B$ be the only
edge of $\BB$. This edge represents any one prescribed pair. Every
vertex of $B$ has degree one, and there is no Berge cycle.

Suppose now that $2\le q\le s<k$. Choose distinct $x_1,\ldots,x_q\in S$
and apply Claim~\ref{cl:lift} with $a=k-s+1\ge2$. Using its notation,
for each $i\in\{1,\ldots,q\}$ and each $y\in Y_i$, include the edge
$h_y=N_L(y)\cup(S\setminus\{x_i\})$ in $\BB$. Each such edge has
size $a+s-1=k$. Distinct vertices of $Y$ have different neighborhoods,
since $a\ge2$ and $L$ has no $4$-cycle. Hence the edges $h_y$ are
distinct and every $b\in B$ has degree $q$, proving~(iii).

To see (i), fix $b$ and $Q$. Let $y_i$ be the unique neighbor of $b$
in $Y_i$ and set $y_{q+1}=y_1$. For each $x_i\in Q$, assign
$h_{y_{i+1}}$ to $\{b,x_i\}$. These edges are distinct and contain the
assigned pairs because $q\ge2$. Every remaining vertex of $Q$ belongs
to all $q$ edges through $b$, so the remaining pairs can be assigned
to distinct unused edges since $|Q|\le q$.

Finally, a Berge cycle of length $\ell$ with all core vertices in $B$
would yield a cycle of length $2\ell$ in $L$, alternating between
the core vertices and the vertices of $Y$ indexing the representatives.
Both lists have distinct entries. Since $L$ has girth greater than
$2M$, such a Berge cycle must have length greater than $M$.
\end{claimproof}

Return to $\{K_4,2K_3\}$ and take $k=3$. If we chose $K_4$ and used
$\rho(K_4,S)=2$ in place of $q$, the last case of Claim~\ref{cl:block}
would apply with $S=\{x_1,x_2\}$ and $a=2$. Take two copies of this
construction disjoint outside $S$. In copy $i$, for $i=1,2$, take
$y\in Y_i$ with neighbors $u,v$. Their other neighbors in $Y_{3-i}$
are distinct since $L$ has no $4$-cycle. The edge $h_y$ represents
$uv$, and these other neighbors index distinct edges representing
$ux_i$ and $vx_i$. The two resulting triangles have disjoint cores
and use six distinct representatives. Thus the two copies already
contain a Berge-$2K_3$.

With $(F,S)$ chosen to minimize $\rho$ over $\PP$, we now construct
$\HH_0$ on $n$ vertices for all sufficiently large $n$. We first provide
representatives for the edges of $J$ and then attach copies of $\BB$
along $S$. Reserve a copy of $V(J)$, including any isolated vertices
of $J$. For each $uv\in E(J)$ take a set $W_{uv}$ of $k-2$ new vertices,
empty if $k=2$. The sets $W_{uv}$ are pairwise disjoint and avoid
$V(J)$. Let $\AAc$ have one edge $h_{uv}=\{u,v\}\cup W_{uv}$ for
each $uv\in E(J)$.

Take $B$ and $\BB$ from Claim~\ref{cl:block} and put $b=|B|$. Partition
the remaining vertices into sets $B_1,\ldots,B_m$ of size $b$ and a
remainder of size less than $b$. On each $S\cup B_i$ place a copy
$\BB_i$ of $\BB$ fixing $S$ pointwise. Leave the remainder isolated.
Set
\(  E(\HH_0)=E(\AAc)\cup\bigcup_{i=1}^m E(\BB_i),
  \;  Z=V(\HH_0)\setminus\bigcup_{i=1}^m B_i.
\)
Since every edge of $\BB_i$ meets $B_i$ and lies in $S\cup B_i$,
the edge sets in this union are pairwise disjoint. Thus
$e(\HH_0)=e(J)+m e(\BB)=O_{\FF,k}(n)$. The exceptional set $Z$
consists of the reserved vertices, the sets $W_{uv}$ and the remainder.
Hence $|Z|\le z$, where $z=|V(J)|+(k-2)e(J)+b-1$.

\begin{claim}\label{cl:free}
The hypergraph $\HH_0$ is Berge-$\FF$-free.
\end{claim}

\begin{claimproof}
Each edge of $\AAc$ contains at most one vertex outside $S$ of degree
at least two in $\HH_0$. Indeed, all vertices of $W_{uv}$ have degree
one. If both $u$ and $v$ lie outside $S$, then $uv\in E(J-S)$, so one
endpoint has degree one in $F$. This endpoint belongs to no $S\cup B_i$
and has degree one in $\HH_0$ as well.

Suppose that $(\phi,\psi)$ is a Berge-$G$ in $\HH_0$ for some
$G\in\FF$. Put $X=\phi^{-1}(S)$. Consider a component of $G-X$
containing an edge $uv$ with both ends of degree at least two in $G$.
The distinct representatives at each endpoint imply that both
$\phi(u)$ and $\phi(v)$ have degree at least two in $\HH_0$. Thus
$\psi(uv)$ cannot be in $\AAc$. It must belong to some $\BB_i$, and
both $\phi(u)$ and $\phi(v)$ lie in $B_i$ since neither lies in $S$.

In fact, the whole component maps into $B_i$. Every hyperedge meeting
$B_i$ belongs to $\BB_i$ and is contained in $B_i\cup S$. Following
paths from $u$ in the component, we see that the image of each
successive vertex stays in $B_i$, as no vertex of $G-X$ maps into $S$.

Any cycle in $G-X$ lies in a component of this kind, because each
vertex on a cycle has degree at least two in $G$. The cycle would
therefore give a Berge cycle of length at most $M$ in $\BB_i$ with
all its core vertices in $B_i$, contrary to Claim~\ref{cl:block}(ii).
It follows that $G-X$ is a forest. Minimality of $s$ and injectivity
of $\phi$ give $s\le |X|\le |S|=s$. Hence $(G,X)\in\PP$, and the
component argument applies to every component contributing to $R(G,X)$.

\begin{samepage}
By Claim~\ref{cl:choice}, some $v\in R(G,X)$ has at least $q$ neighbors
in $X$ and a neighbor $w$ in its component of $G-X$. Both $\phi(v)$
and $\phi(w)$ lie in one block $B_i$. Thus $\psi(vw)$ meets $B_i$
in at least two vertices, ruling out the first alternative in
Claim~\ref{cl:block}(iii). The second gives the contradiction
\(
    q+1\le d_G(v)\le d_{\HH_0}(\phi(v))
              =d_{\BB_i}(\phi(v))\le q. \qedhere
\)
\end{samepage}
\end{claimproof}

\begin{claim}\label{cl:extension}
Put $p=|R|$ and $D=\binom{z+bp}{k}+p$. Every extension $\HH$ of
$\HH_0$ with $e(\HH)>e(\HH_0)+Dn$ contains a Berge copy of the
chosen graph $F$.
\end{claim}

\begin{claimproof}
Let $\DD$ be the hypergraph on $V(\HH_0)$ with edge set
$E(\HH)\setminus E(\HH_0)$. Since $|Z|\le z$ and $|B_i|=b$, we can
apply Claim~\ref{cl:forest} to $T=F[R]$ and $Z,B_1,\ldots,B_m$.
We obtain a Berge-$T$ in $\DD$ mapping each $v\in R$ to some
$b_v\in B_{i(v)}$, with the indices $i(v)$ pairwise distinct.
Keep every vertex of $J$ at its original position. This defines an
injection on $V(F)$ because $V(J)\subseteq Z$.

Use the representatives in $\DD$ for the edges of $T$ and the fixed
edges $h_{uv}$ of $\AAc$ for the edges of $J$. For each $v\in R$ put
$Q_v=N_F(v)\cap S$. The choice of $(F,S)$ gives $|Q_v|\le q$, so
Claim~\ref{cl:block}(i) provides distinct representatives in
$\BB_{i(v)}$ for all pairs $\{b_v,x\}$ with $x\in Q_v$.
Different vertices $v$ use different copies of $\BB$. These copies
have disjoint edge sets, all disjoint from $E(\DD)$ and $E(\AAc)$.
Since no edge of $F$ joins $R$ to $V(J)\setminus S$, we have
assigned distinct representatives to all edges of $F$. This completes
a Berge-$F$ in $\HH$.
\end{claimproof}

By Claim~\ref{cl:free}, we can extend $\HH_0$ to an inclusion-maximal
Berge-$\FF$-free hypergraph $\HH$. Since $F\in\FF$, this saturated
hypergraph contains no Berge-$F$. Claim~\ref{cl:extension} gives
\[
   f(n)\le e(\HH)\le e(J)+m e(\BB)
   +\left(\binom{z+bp}{k}+p\right)n=O_{\FF,k}(n).
\]
Indeed, $m\le n/b$ and the parameters $b,z,p,J$ and $\BB$ depend
only on $\FF$ and $k$. This proves the upper bound. If \textup{(i)}
fails, the isolated vertex argument now gives \textup{(ii)}. The two
alternatives are mutually exclusive since $\lfloor n/k\rfloor$ tends
to infinity.
\end{proof}

In case \textup{(i)} of Theorem~\ref{thm:main} the saturation number
is bounded, and in case \textup{(ii)} it is at most $Cn$ for all
sufficiently large $n$. Thus $\sat_k(n,\Berge\FF)=O_{\FF,k}(n)$ in
both cases, proving Conjecture~\ref{conj:linear}.

\begin{samepage}
\section*{Acknowledgements}
We used OpenAI Codex, a generative AI tool, to help develop the
argument involving isolated vertices and to check steps in the proof,
including the choice of distinct representatives in
Claims~\ref{cl:block} and~\ref{cl:extension}. We also used it to test
the construction on small graphs, cross-check the references, organize
the manuscript, and draft and revise the English text. The proof is
independent of these computations and requires no external data.
All three authors have checked the construction and the references
and take full responsibility for the article. We received no specific
grant for this research and declare no competing interests.
\end{samepage}

\end{document}